\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\IfFileExists{txfonts.sty}{\usepackage{txfonts}}{\usepackage{lmodern}}}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Positive preimages and terminal-noise obstructions for quantum Gibbs states},pdfauthor={Mark Gladden},pdfsubject={C132 / ABPH531-20261015-001-c004a}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{bridgelemma}{Modular--growth bridge}
\theoremstyle{definition}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\cb}{\mathrm{cb},\infty\to\infty}
\newcommand{\D}{\mathcal D}
\newcommand{\N}{\mathcal N}
\newcommand{\A}{\mathcal A}
\newcommand{\cB}{C_{\mathrm B}}
\newcommand{\Wspin}{W_{\mathrm{sp}}}
\newcommand{\pcom}{p_{\mathrm{com}}}
\newcommand{\psharp}{p_{\mathrm{sh}}}

\title{Positive preimages and terminal-noise obstructions\\for quantum Gibbs states}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{6 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A finite-temperature Gibbs state has full rank, but its positive preimage under a fixed local noise channel need not survive the thermodynamic limit. We study the entire channel output set, allowing arbitrary entangled pre-noise inputs. For a two-dimensional transverse-field Ising model in a controlled single-phase regime, the half trace distance to this set tends to one for every fixed qubit channel with a nonscalar left multiplier of its Kraus span. This includes all Choi-rank-two and full-Choi-rank channels. Established factorial operator growth, a one-sided modular bound, and a differential identity yield the obstruction; aligned amplitude damping remains excluded on a fixed longitudinal-field interval. In contrast, bounded-degree commuting Gibbs states admit exact simultaneous preimages for a volume- and dimension-independent allowance of local noise at every fixed finite temperature. In a separate conserved-flag model, a finite witness gives exponential separation from correlated classical resets whose probabilities have a positive floor conditioned on all other reset bits, without clustering or mixing. Finally, parity-correlated reset blocks show that this floor does not imply an independent terminal depolarizing factor: a growing-block family agrees locally with independent resets yet has asymptotically maximal half diamond distance from every fixed positive-strength terminal factor.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Selected finite statements have supplied Lean evidence; the main asymptotic results are analytic. See Section~\ref{sec:formal} and Appendix~\ref{app:formal}.\end{center}
\vspace{0.6em}]
\section{Introduction}\label{sec:intro}
\begin{table*}[t]
\centering\small
\caption{Four questions about channel output sets. Pre-noise inputs are arbitrary in every row. The Ising and conserved-flag rows concern different Hamiltonians; the parity row is a channel-level result without a Gibbs target.}\label{tab:scope}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.17\textwidth}>{\raggedright\arraybackslash}p{.31\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Setting & Fixed assumptions & Conclusion and its boundary\\
\midrule
Ising, Theorem~\ref{thm:ising} & Two-dimensional model; conditions \eqref{eq:isingparameters}; $h=0$; fixed $\Phi$ with $\mathcal L_\Phi\ne\C I$ & Half trace distance tends to one. Includes all Choi ranks two and four, not all rank-three channels. The limit is not uniform near a unitary channel.\\[4pt]
Commuting, Theorem~\ref{thm:commuting} & Pairwise commuting terms; bounded interaction degree and local strength; fixed finite $\beta$ & Exact simultaneous strictly positive preimage below an explicit volume- and dimension-independent noise budget. No preparation algorithm or separability assumption.\\[4pt]
Conserved flags, Theorem~\ref{thm:correlated} & Different, four-dimensional-site model; $\beta>2\cB$; finite flag energy; classical input-independent resets with full-exterior floor $p_*>0$ & Finite-volume exponential separation, uniform over the admissible reset laws and inputs. Exact shielding replaces clustering; coherent noise and flag-mixing perturbations are not covered.\\[4pt]
Parity blocks, Theorems~\ref{thm:parity}--\ref{thm:growing} & Odd blocks; fixed parity bias $\theta$; growing block size for the asymptotic family; each fixed terminal strength $q>0$ & Exact factor threshold; locally independent resets but globally maximal half diamond distance from terminal-factor channels. Not one fixed stationary finite-range environment.\\
\bottomrule
\end{tabularx}
\vspace{3pt}
\parbox{\textwidth}{\footnotesize Corollary~\ref{cor:field} adds a fixed longitudinal-field interval for aligned amplitude damping, not for all rank-two channels. Formal coverage is separated from these scientific hypotheses in Appendix~\ref{app:formal}.}
\end{table*}

Fix a local noise channel and ask which many-body states can occur immediately after it. The input may be entangled, nonlocal, and arbitrarily difficult to prepare. Even with that freedom, the output set can exclude a thermal state. The relevant question is not whether an individual finite-volume Gibbs matrix has full rank: it does. The question is whether a positive preimage survives a \emph{fixed} terminal noise strength as the system grows.

The distinction is between two quantifiers. For a fixed faithful finite state, continuity of the inverse depolarizing map gives a positive preimage at sufficiently small strength. That allowable strength may shrink with volume. We ask when it can instead be chosen uniformly, and when every fixed positive strength is eventually obstructed. Equation~\eqref{eq:outputdistance} measures exclusion from the whole output set; distance tending to one is stronger than failure of exact inversion. Table~\ref{tab:scope} separates the four settings studied here.

\paragraph{Flag-free exclusion.}
Our principal negative result fixes a two-dimensional Ising Hamiltonian and temperature before choosing the channel. Every qubit channel with a nonscalar left multiplier of its Kraus span has a finite observable separating the limiting thermal state from its output set. Disjoint copies of that observable give asymptotically maximal trace distance, uniformly over all pre-noise inputs. The criterion covers all Choi-rank-two and full-Choi-rank channels, but not every rank-three channel.

The proof combines three inputs with different roles. Bouch's lattice trees and Cao's positive Pauli graph provide factorial operator growth~\cite{Bouch,Cao}. Borgs, Koteck\'y, and Ueltschi (BKU) provide the single-phase equilibrium limit and clustering~\cite{BKU}. The standard modular characterization of bounded right multiplication, stated precisely by Ando and coauthors with its earlier attribution to Connes and Ando--Haagerup, connects the two~\cite{Ando}. These are inherited inputs, not new growth or equilibrium theorems. The non-Hermitian step is essential: Gaussian regularization and a differential identity reconstruct a Hermitian orbit from a one-sided modular bound. They permit the rank-two channel conclusion without incorrectly reflecting a non-Hermitian observable.

\paragraph{Simultaneous positive preimages.}
For commuting interactions of bounded degree and strength, an explicit allowance of local noise is independent of volume and local dimension at each fixed finite temperature. This is a simultaneous inverse on all sites, not an iteration of separate one-site tests. The proof localizes inverse-channel insertions and uses an ordered matrix version of the familiar scalar polymer-ratio induction~\cite{Bissacot}. Retaining multiplication order and proving positivity of the \emph{actual inverse image} are the decisive points.

\paragraph{Correlated resets and terminal factors.}
A different, conserved-flag Hamiltonian supplies exact conditional Gibbs blocks. It yields finite-volume exponential separation from classical reset patterns with a positive reset probability conditioned on \emph{every other reset bit}. The competing input may still be entangled; neither thermal clustering nor noise mixing is assumed. Finally, an exact parity-block calculation shows that this conditional floor need not imply a composition with independent terminal depolarization. Repeating growing blocks gives maximal global separation even though every fixed-size reduced channel eventually equals independent half resets.

\paragraph{Relation to preparation and recovery.}
Our object is a prescribed channel's output set, not a complete preparation protocol. High-temperature Gibbs-state separability and preparation~\cite{BLMT}, finite entanglement range in chains~\cite{BakshiChain}, and constant-depth one-dimensional preparation~\cite{PilatowskyChain} address different structural or operational questions. Separability alone is not a certificate of a uniformly positive inverse under a specified local channel. Likewise, local Markov recovery of Gibbs states allows a recovery operation after loss of a region~\cite{ChenRouze}; no such post-noise operation is allowed here. The present exclusions are therefore not fault-tolerance no-go theorems.

At the channel level, Doeblin order comparisons with replacement maps~\cite{Hirche,George} differ from a compositional terminal factor. Local channel reconstruction under decay of conditional mutual information~\cite{LiuWild} also has hypotheses and an error criterion different from our parity family. Section~\ref{sec:parity} makes those distinctions explicit. Sections~\ref{sec:preimages}--\ref{sec:parity} give the statements and mechanisms; Appendices~\ref{app:ising}--\ref{app:parity} supply the detailed proofs. Formal evidence and retained branches are documented separately, without enlarging the claims here.

\section{Preimages and local certificates}\label{sec:preimages}
All finite systems have tensor-product Hilbert spaces. A positive preimage of $\rho$ under a channel $\Phi$ is a density matrix $\sigma$ with $\Phi(\sigma)=\rho$; no efficiency condition is part of this definition. A channel is completely positive and trace preserving (CPTP). We write $\Phi^*$ for its Hilbert--Schmidt adjoint and $A^\dagger$ for the adjoint of an operator. Define
\begin{equation}\label{eq:reset}
 E_i(X)=\frac{I_i}{d_i}\otimes\Tr_iX,\qquad
 \D_{p,i}=(1-p)\id+pE_i.
\end{equation}
Here $0\le p\le1$. These reset maps equal their Hilbert--Schmidt adjoints. State distance is $\frac12\norm{\rho-\sigma}_1$; channel distance is $\frac12\norm{\Phi-\Psi}_\diamond$. Both have maximum one on the corresponding normalized objects. The normalized Choi state is $J(\Phi)=(\id\otimes\Phi)(\Omega_d)$, with $\Omega_d$ the rank-one maximally entangled projector.

For a finite-volume Gibbs state $\rho_{\beta,\Lambda}=e^{-\beta H_\Lambda}/\Tr e^{-\beta H_\Lambda}$, terminal-noise exclusion means
\begin{equation}\label{eq:outputdistance}
 d_\Lambda(\Phi)=\inf_{\sigma\ge0,\ \Tr\sigma=1}
 \frac12\norm{\rho_{\beta,\Lambda}-\Phi^{\otimes\Lambda}(\sigma)}_1.
\end{equation}
\begin{figure*}[t]
\centering
\includegraphics[width=0.96\textwidth]{figures/output_set_task.pdf}
\caption{The terminal-noise question in \eqref{eq:outputdistance}. The pre-noise input is arbitrary, including entangled states. The target is tested against the entire output set of the prescribed final channel, rather than against one preparation algorithm. The output-set geometry is schematic; the diagram does not assert exclusion for every Gibbs state or every channel.}\label{fig:task}
\end{figure*}

No locality, separability, or efficient preparation condition is placed on $\sigma$. A statement $d_\Lambda(\Phi)\to1$ fixes $H$, $\beta$, and $\Phi$ before taking the volume limit. It does not assert uniformity over channels approaching a unitary with the volume.

\subsection{A sharp one-site diagnostic}
For a faithful state $\rho$, let $p_i^\star$ be the supremum of reset strengths with a positive preimage when only site $i$ is reset. Direct inversion gives
\begin{equation}\label{eq:sharp}
 \D_{p,i}^{-1}(\rho)=\frac{\rho-pE_i(\rho)}{1-p},\qquad
 p_i^\star=\norm{\rho^{-1/2}E_i(\rho)\rho^{-1/2}}^{-1}.
\end{equation}
The inverse formula is for $p<1$; the threshold is understood as a supremum, including the possible endpoint one. Positivity is equivalent to $I-p\rho^{-1/2}E_i(\rho)\rho^{-1/2}\succeq0$.

For a unitary error basis $\{U_a\}_{a=1}^{d_i^2}$ at site $i$ and a Gibbs state, put
\begin{equation}\label{eq:twirl}
 B_a=e^{\beta H/2}U_a e^{-\beta H/2},\qquad
 M_i=d_i^{-2}\sum_a B_aB_a^\dagger.
\end{equation}
The unitary twirl equals $E_i$, so $M_i$ is the operator in \eqref{eq:sharp}. With $G=\max_a\norm{B_a}$,
\begin{equation}\label{eq:thresholdgrowth}
 G^{-2}\le p_i^\star\le
 \min\{1,d_i^2/\norm{B_a}^2\}\quad\text{for every }a.
\end{equation}
Thus imaginary-time norm growth can force the local allowance to zero. Separate one-site positive preimages, however, do not imply a simultaneous positive preimage. Section~\ref{sec:commuting} proves the latter directly under commuting interactions.

\subsection{Kraus-span certificates}
If $\Phi(X)=\sum_jK_jXK_j^\dagger$, define
\begin{equation}\label{eq:multiplier}
 V_\Phi=\Span\{K_j\},\qquad
 \mathcal L_\Phi=\{A:AV_\Phi\subseteq V_\Phi\}.
\end{equation}
The span, and hence its left-multiplier algebra, does not depend on the chosen Kraus representation. The multiplier algebra need not be closed under adjoints; non-Hermitian multipliers cannot be discarded. Finite-dimensional Choi support gives
\begin{equation}\label{eq:cpdom}
 A\in\mathcal L_\Phi
 \quad\Longleftrightarrow\quad
 C\Phi-\Ad_A\circ\Phi\text{ is CP for some }C\ge0,
\end{equation}
where $\Ad_A(X)=AXA^\dagger$. Indeed, positive semidefinite matrices admit a finite order bound precisely when the support of the smaller matrix is contained in that of the larger one. Vectorizing the Kraus operators identifies the relevant supports with $V_\Phi$ and $AV_\Phi$.

Let $A$ act at a chosen root site, and let $0\preceq P\preceq I$ act on a finite block containing that root. All unmarked actions on the other sites are identities. Then \eqref{eq:cpdom} produces
\begin{equation}\label{eq:localwitness}
 W=CP-A^\dagger PA,\qquad
 (\Phi_{\rm root}^*\otimes\id)(W)\succeq0.
\end{equation}
Other local channel adjoints preserve this inequality. Consequently $W$ has nonnegative expectation on every output, including outputs from inputs entangled across the tested block and its exterior. If the target has $\omega(W)=-\epsilon<0$, this is a finite observable separating the two classes. Complete positivity, rather than positivity without references, is essential to this inference.

\subsection{Amplification without a product-input assumption}\label{sec:amplifier}
Suppose a translation-invariant limiting state $\omega$ clusters exponentially for fixed local observables, and a Hermitian $W$ on a fixed block has $\omega(W)=-\epsilon$. Let its spectral width be $D_W$. Place $k$ disjoint translates $W_j$ on a fixed-spacing sublattice. Clustering gives a finite $K_W$ with
\begin{equation}\label{eq:var}
 \Var_\omega\Big(\sum_{j=1}^kW_j\Big)\le K_Wk.
\end{equation}
Because the supports are disjoint, the $W_j$ commute. One may measure each block observable and threshold their sum; this does not require the target or competing input to factor. The test $T_k=\one\{\sum_jW_j\le-k\epsilon/2\}$ has target acceptance at least $1-4K_W/(k\epsilon^2)$.

For the competing block channel $\Psi$, assume $\Psi^*(W)\succeq0$. The scalar Hoeffding bound applied to each state $X\mapsto\langle v,\Psi^*(X)v\rangle$, for unit $v$, yields the operator inequality
\begin{equation}\label{eq:mgfproduct}
 \Psi^*(e^{-tW})\preceq e^{t^2D_W^2/8}I,\qquad t\ge0.
\end{equation}
Tensoring these positive inequalities bounds $T_k$ on \emph{any} input by $\exp[-k\epsilon^2/(2D_W^2)]$. Thus, if finite-volume Gibbs states converge locally to $\omega$,
\begin{equation}\label{eq:fixedk}
 \liminf_{\Lambda\nearrow\Z^2}d_\Lambda(\Phi)\ge
 1-\frac{4K_W}{k\epsilon^2}-e^{-k\epsilon^2/(2D_W^2)}.
\end{equation}
Take the volume limit at fixed $k$, then $k\to\infty$. No uniform finite-volume clustering estimate or volume-exponential target error is asserted by this argument. The product structure used in \eqref{eq:mgfproduct} is that of the channel adjoints and disjoint observables, not of the input state. Adversarial channel-testing theory treats related distinctions under more general testing models~\cite{Hayashi}; the elementary test here is sufficient for our particular output sets.

\section{A flag-free Ising obstruction}\label{sec:ising}
On the odd square torus $\Lambda_L=(\Z/(2L+1)\Z)^2$, consider
\begin{equation}\label{eq:ising}
 H_L^{\rm I}(h)=g\sum_x(I-X_x)+J\sum_{\langle x,y\rangle}Z_xZ_y
                      +h\sum_xZ_x,
\end{equation}
with $g,J>0$. Write $\rho^{\rm I}_{\beta,L}(h)=e^{-\beta H_L^{\rm I}(h)}/\Tr e^{-\beta H_L^{\rm I}(h)}$. All sums below use these periodic boundaries unless stated otherwise. There are no auxiliary flags in this model.

Let $\beta_0,\Gamma>0$ be the constants in the one-product-phase application of Borgs--Koteck\'y--Ueltschi (BKU), detailed in Appendix~\ref{app:ising}. Set
\begin{equation}\label{eq:isingparameters}
 \begin{gathered}
 \cB=4^{21},\qquad \lambda_0=(4e\beta_0e^{2\Gamma})^{-1},\\
 \frac{J}{2g}<\frac{\lambda_0}{2},\qquad
 2g\beta>2\beta_0,\qquad
 \beta>\frac{4\cB}{\sqrt{gJ}}.
 \end{gathered}
\end{equation}
These are sufficient, very conservative conditions. They can be satisfied by choosing $J/g$ sufficiently small and then $\beta$ sufficiently large. Neither the BKU constants nor a useful finite witness size is numerically evaluated here.

\begin{theorem}[Fixed-channel Ising exclusion]\label{thm:ising}
Fix $g,J,\beta$ satisfying \eqref{eq:isingparameters} and set $h=0$. For every fixed qubit CPTP map $\Phi$ with $\mathcal L_\Phi\ne\C I$,
\begin{equation}\label{eq:isingconclusion}
 \lim_{L\to\infty}\inf_{\sigma_L\ge0,\ \Tr\sigma_L=1}
 \frac12\norm{\rho^{\rm I}_{\beta,L}(0)-\Phi^{\otimes\Lambda_L}(\sigma_L)}_1=1.
\end{equation}
The class includes every Choi-rank-two channel, every full-Choi-rank channel, and every rank-three channel whose one-dimensional Choi kernel is a product vector.
\end{theorem}
A unitary channel is excluded from the hypotheses and has the full state space as its output set. For rank-three channels with an entangled Choi-kernel vector, $\mathcal L_\Phi=\C I$; Theorem~\ref{thm:ising} makes no general assertion about that class. Choi rank means Kraus rank, not the rank of the channel as a superoperator.

\paragraph{Proof mechanism.}
The argument has four interfaces: growth of the $X$ and $Z$ seeds; a single-phase equilibrium state for the same interaction; a right-boundedness obstruction yielding a local channel witness; and the fixed-$k$ amplification of Section~\ref{sec:amplifier}. Appendix~\ref{app:ising} treats these interfaces separately. Put $\delta(A)=i[H^{\rm I}(0),A]$ on local observables and
\begin{equation}\label{eq:growthradius}
 a_A=\limsup_{n\to\infty}
       \left(\frac{\norm{\delta^n A}}{n!}\right)^{1/n}.
\end{equation}
Cao's positive Pauli graph and Bouch's tree count give
\begin{equation}\label{eq:seedgrowth}
 a_{X_0},a_{Z_0}\ge\frac{\sqrt{gJ}}{\cB}>\frac2\beta.
\end{equation}
Appendix~\ref{app:ising} records the coupling factors and the extension to the $X$ seed. The BKU theorem supplies a translation-invariant periodic local limit $\omega$, exponential clustering for fixed local observables, and the Kubo--Martin--Schwinger (KMS) equilibrium condition at inverse temperature $\beta$. The global $X$-flip preserves $\omega$.

Call $A$ right bounded in $\omega$ if, for some finite $K$,
\begin{equation}\label{eq:rightbounded}
 \omega(A^\dagger B^\dagger BA)\le K^2\omega(B^\dagger B)
                       \quad\text{for all local }B.
\end{equation}
For a faithful finite matrix state, the least such $K$ is $\norm{\rho^{-1/2}A\rho^{1/2}}$. This follows by writing $BA\rho^{1/2}=(B\rho^{1/2})(\rho^{-1/2}A\rho^{1/2})$. Thus \eqref{eq:rightbounded} is the equilibrium-state counterpart of the imaginary-time norm in \eqref{eq:twirl}, but the infinite-volume condition is tested against all local $B$ in the actual state $\omega$.

\begin{bridgelemma}
Let $Q=Q^\dagger$ be a smooth local observable in a finite-range spin dynamics with a faithful $\beta$-KMS representation. If $cQ+d\delta Q$ is right bounded and $(c,d)\ne(0,0)$, then $a_Q\le2/\beta$.
\end{bridgelemma}
Finite-range local observables lie in the domain of every iterate of the derivation. Appendix~\ref{app:ising}, Sections~A.3--A.4, proves this implication.

The modular criterion and Gaussian smoothing bound the orbit of a right-bounded $A$ on the \emph{lower} physical-time strip $-\beta/2\le\operatorname{Im}z\le0$. For a Hermitian $Q$, reflection gives $a_Q\le2/\beta$. For a non-Hermitian combination $B=cQ+d\delta Q$, $d\ne0$, first take Gaussian averages $Q_\tau,B_\tau$ as in \eqref{eq:gaussian}. Their entire orbits satisfy
\begin{equation}\label{eq:odeintro}
 \frac{d}{dz}\alpha_z(Q_\tau)=-\frac cd\alpha_z(Q_\tau)+\frac1d\alpha_z(B_\tau)
\end{equation}
This identity reconstructs the Hermitian orbit from its one-sided forcing term. The strip estimate is uniform in $\tau$; taking $\tau\downarrow0$ after the fixed-order Cauchy estimate yields $a_Q\le2/\beta$ if $B$ is right bounded. This avoids assuming that $B^\dagger$ is right bounded.

For $A=a_0I+aX_0+bY_0+cZ_0$, the flip isolates $X_0$ if $a\ne0$. Otherwise $\delta Z_0=-2gY_0$ puts the nonscalar part in the form covered by \eqref{eq:odeintro}. Equation~\eqref{eq:seedgrowth} therefore implies that the right-bounded one-site matrices are exactly $\C I$. Choosing any nonscalar $A\in\mathcal L_\Phi$ makes \eqref{eq:rightbounded} fail for the finite constant in \eqref{eq:cpdom}. A positive local $P$ then gives \eqref{eq:localwitness} with $\omega(W)<0$. The amplification in Section~\ref{sec:amplifier} completes the proof. In particular, the witness is taken in the actual infinite-volume state, not in an isolated Gibbs box substituted for a marginal.

\subsection{Amplitude damping and a longitudinal field}
Let $P_\pm=|\!\pm x\rangle\langle\pm x\!|$ and
\begin{equation}\label{eq:damping}
 \begin{aligned}
 L_+&=|+x\rangle\langle-x|=(Z-iY)/2,\\
 K_0&=P_++\sqrt{1-\gamma}\,P_-,\qquad K_1=\sqrt\gamma L_+,\\
 \A^X_\gamma&=\Ad_{K_0}+\Ad_{K_1},\qquad 0<\gamma\le1.
 \end{aligned}
\end{equation}
For $C_\gamma=(1-\gamma)/\gamma$,
\begin{equation}\label{eq:dampingcertificate}
 C_\gamma\A^X_\gamma-\Ad_{L_+}\circ\A^X_\gamma
                                      =C_\gamma\Ad_{K_0}
\end{equation}
is CP, including $\gamma=1$. Since
$L_+=Z/2+i\delta Z/(4g)$, its right boundedness would contradict the $Z$ growth bound without invoking the flip symmetry.

\begin{corollary}[A fixed field interval]\label{cor:field}
Under \eqref{eq:isingparameters}, set
\begin{equation}\label{eq:hstar}
 h_*=2g e^\Gamma\lambda_0=\frac{g}{2e\beta_0e^\Gamma}.
\end{equation}
For every fixed $|h|\le h_*$ and every fixed $\gamma\in(0,1]$, the limit in \eqref{eq:isingconclusion} equals one with $\rho^{\rm I}_{\beta,L}(h)$ and $\Phi=\A^X_\gamma$.
\end{corollary}
The interval is independent of the damping strength, but the witness and convergence estimates need not be. For $h\ne0$, the proof retains the $Z$ growth and the exact identity $\delta_hZ=-2gY$; it does not retain the flip decomposition of every one-site matrix. Thus Corollary~\ref{cor:field} is not an all-rank-two statement at nonzero field. The statement also differs from an open ball of arbitrary Hamiltonian perturbations uniform down to zero damping. A retained fixed-noise-floor stability result is described separately in the deferred-findings note.

\subsection{Robustness of a fixed channel witness}\label{sec:channelrobust}
Suppose $W$ is a block witness for a fixed $\Phi$, with $\omega(W)=-\epsilon$ and support on $m$ sites. The shifted observable $\overline W=W+\epsilon I/4$ has target mean $-3\epsilon/4$ and a channel-adjoint margin $\epsilon I/4$. Tensor telescoping gives
\begin{equation}\label{eq:channelradius}
 \begin{gathered}
 \norm{\Psi_i-\Phi}_\diamond\le
       \frac{\epsilon}{8m\norm W}\quad\text{at every site}\\
 \Longrightarrow\quad
 (\otimes_i\Psi_i)^*(\overline W)\succeq\frac\epsilon8I.
 \end{gathered}
\end{equation}
The same test therefore handles heterogeneous channels in this neighborhood and convex mixtures of such outputs. The radius is positive for each fixed witness, not uniform near a unitary channel.

This stability covers some channels that the exact multiplier criterion misses. For $0<\gamma<1$,
\begin{equation}\label{eq:rankthree}
 \Xi_{\gamma,\eta}=(1-\eta)\A^X_\gamma+\eta\Ad_Z,
 \qquad 0<\eta<1,\quad \eta\le\frac{\epsilon}{16m\norm W},
\end{equation}
has Choi rank three and a scalar left-multiplier algebra, but remains excluded. In the $X$ basis its Kraus span has orthogonal complement generated by $\operatorname{diag}(-\sqrt{1-\gamma},1)$, an invertible matrix. This is a local robustness example, not a classification of all rank-three channels.

\section{Exact preimages for commuting interactions}\label{sec:commuting}
Let $H_V=\sum_Xh_X$ on an arbitrary finite set of sites, with $h_X=h_X^\dagger$ and $[h_X,h_Y]=0$. The interaction graph joins sites that occur in the support of a common term. Assume its maximum degree is $\Delta_G$ and
\begin{equation}\label{eq:commbudget}
 g_0=\sup_{i\in V}\sum_{X\ni i}\norm{h_X}<\infty.
\end{equation}
The notation $g_0$ here is a local norm budget, not the Ising field $g$. The graph is a graph of physical sites, not the graph whose vertices are interaction terms. Local dimensions may be arbitrary finite integers; neither they nor the volume enter the following sufficient threshold.

\begin{theorem}[Simultaneous commuting-Gibbs extraction]\label{thm:commuting}
For $0\le\beta<\infty$, put
\begin{equation}\label{eq:pcom}
 a_G=\max\{4,\Delta_G^2\},\qquad
 \pcom=\frac{e^{-2\beta g_0}}{e\,a_G(\Delta_G+2)}.
\end{equation}
If $0\le p_i<\pcom$ at every site, then
\begin{equation}\label{eq:commutingpreimage}
 \begin{gathered}
 \sigma_V=(\otimes_i\D_{p_i,i}^{-1})(\rho_{\beta,V})>0,\qquad
 \Tr\sigma_V=1,\\
 (\otimes_i\D_{p_i,i})(\sigma_V)=\rho_{\beta,V}.
 \end{gathered}
\end{equation}
More generally, let each $\Phi_i$ be an invertible one-site CPTP map and let
\begin{equation}\label{eq:inversebudget}
 F_i=\Phi_i^{-1}-\id,\qquad
 \eta_i=\norm{F_i}_{\cb}.
\end{equation}
If $\sup_i\eta_i<\pcom$, then $(\otimes_i\Phi_i^{-1})(\rho_{\beta,V})$ is a strictly positive normalized preimage.
\end{theorem}
The norm in \eqref{eq:inversebudget} is the completely bounded operator norm of the \emph{Schr\"odinger-picture} map, allowing arbitrary matrix references. The inverse is not asserted to be positive on other states. The theorem requires neither a product-basis diagonalization nor separability, clustering, a unique phase, or an algorithm for preparing $\sigma_V$. It gives a fixed-temperature allowance, not one uniform as $\beta\to\infty$.

Here is the mechanism. For an insertion set $S$, let $H_S$ be the sum of interaction terms touching $S$. For one-site maps $M_i$, exact commutation and the bimodule property outside $S$ give
\begin{equation}\label{eq:localization}
 \begin{aligned}
 Q_S&=\rho^{-1/2}M_S(\rho)\rho^{-1/2}\\
 &=e^{\beta H_S/2}M_S(e^{-\beta H_S})e^{\beta H_S/2},
 \qquad M_S=\prod_{i\in S}M_i.
 \end{aligned}
\end{equation}
For resets, $Q_S\succeq0$ and $\norm{Q_S}\le e^{2\beta g_0|S|}$. For the $F_i$, the bound has the additional factor $\prod_{i\in S}\eta_i$. Distinct graph components factor into commuting weights, even when their enlarged operator supports overlap. Incompatible weights need not commute. This distinction also separates our argument from the vector-valued cluster expansion of Bluhm, Capel, and P\'erez-Hern\'andez~\cite{Bluhm}: their effective-Hamiltonian result assumes a commutative algebra preserved by partial expectations. We use neither that stronger hypothesis nor their scalar-like logarithmic expansion.

Expanding the inverse image therefore gives a matrix polymer gas over connected insertion sets. Its ordered ratios remain within a fixed distance of the identity under \eqref{eq:pcom}; hence the gas is invertible. Along the actual Hermitian inverse-image homotopy from the identity, invertibility prevents an eigenvalue from crossing zero. This is the positivity step. Scalar partition-function nonvanishing alone would not prove it. Appendix~\ref{app:commuting} gives the complete recurrence and the slightly larger sufficient threshold
\begin{equation}\label{eq:psharp}
 \psharp=\frac{e^{-2\beta g_0}}{a_G}(1-r)r^{\Delta_G+1},
 \qquad r=\frac{\Delta_G+1}{\Delta_G+2},
\end{equation}
used with strict inequalities.

Recent one-dimensional Gibbs-state results offer a useful comparison. Bakshi, Choi, and Pilatowsky-Cameo establish finite entanglement range and bounded local filters; Pilatowsky-Cameo, Styliaris, Bakshi, and Malz give constant-depth preparation structures with explicitly full-rank block factors~\cite{BakshiChain,PilatowskyChain}. These are useful qualitative comparisons, not substitutes for the quantitative inverse-image proof above. A local-filter route to small-noise extraction additionally needs a uniform lower eigenvalue bound on the relevant full-rank factors and uniform filter bounds; mere block separability does not supply those data. No new extraction theorem is inferred here solely from separability or circuit depth. The archive also records separate one-dimensional and near-commuting results under their own hypotheses.

\section{Thermal exclusion under correlated resets}\label{sec:correlated}
The preceding Ising theorem does not assume flags, but it uses a thermodynamic state and clustering. A different model has an exact conditional product structure that yields a fully finite-volume result without either assumption.

At each site place a flag qubit and a spin qubit, so the physical local dimension is four. Write $n_x=|1\rangle\langle1|$ on the flag and take a free-boundary square region $\Lambda$ with
\begin{equation}\label{eq:flagHamiltonian}
 H^{\rm F}_\Lambda=\Delta_f\sum_xn_x+
       \sum_{x\to y\subset\Lambda}n_xn_y Z_{s_x}X_{s_y}.
\end{equation}
The oriented nearest-neighbor edges point right and up. The real flag energy $\Delta_f$ is any fixed finite number. The conserved flags are part of the physical system, not free external controls.

For $\beta>2\cB$ and each fixed $0<q<1$, the Bouch growth input and \eqref{eq:thresholdgrowth} supply a finite active spin block $B$, root $r$, positive contraction $P$, and $\epsilon>0$ such that
\begin{equation}\label{eq:flagspinwitness}
 \begin{gathered}
 \rho_B=e^{-\beta H_B}/\Tr e^{-\beta H_B},\qquad
 \Wspin=P-qE_r^{\rm spin}(P),\\
 -qI\preceq\Wspin\preceq I,\qquad \Tr(\rho_B\Wspin)\le-\epsilon,\\
 (\D_q^{\rm spin})^*(\Wspin)=(1-q)P\succeq0.
 \end{gathered}
\end{equation}
The existence of $B$ is an analytic growth statement; no numerically useful violating Bouch box is supplied. Appendix~\ref{app:flag} gives the normalized finite-witness construction.

Surround $B$ by a collar $C$ containing all its exterior neighbors and put $S=B\cup C$. A cell is \emph{good} when the flags on $B$ are one and those on $C$ are zero. The bonds crossing the active boundary then vanish literally. Conditional on all target flags, every good interior has state $\rho_B$, and disjoint good interiors are independent tensor factors. The collar spins are maximally mixed.

For any exterior flag configuration, the conditional probability that $S$ is good is at least
\begin{equation}\label{eq:flagfloor}
 a=2^{-|S|}e^{-\beta K_S}>0,\qquad
 K_S\le (|\Delta_f|+4)|S|.
\end{equation}
This follows by changing flags within $S$ and bounding the change of the \emph{logarithm of the trace partition function}. It does not use the false operator-monotonicity assertion for the matrix exponential. For $m$ disjoint translated cells and their number $N$ of good cells, conditional iteration gives
\begin{equation}\label{eq:goodtail}
 \Pr_\rho(N<am/2)\le e^{-am/8}.
\end{equation}
The flags themselves need not be independent. Here and below $a$ refers to a \emph{thermal flag event}; it is not the environmental reset floor $p_*$ introduced next.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.58cm,y=.58cm,>=Stealth,font=\footnotesize]
\definecolor{cblue}{HTML}{17649B}
\definecolor{corange}{HTML}{BD5B1C}
\fill[cblue!8] (.55,.55) rectangle (3.45,3.45);
\draw[dashed,cblue] (.55,.55) rectangle (3.45,3.45);
\foreach \x in {1,2,3}{
 \foreach \y in {1,2}{\draw[->,cblue,thin] (\x,\y+.13)--(\x,\y+.87);}
}
\foreach \x in {1,2}{
 \foreach \y in {1,2,3}{\draw[->,cblue,thin] (\x+.13,\y)--(\x+.87,\y);}
}
\foreach \x in {1,2,3}{\foreach \y in {1,2,3}{\fill[cblue] (\x,\y) circle(.11);}}
\foreach \x in {0,1,2,3,4}{
 \draw[cblue,fill=white] (\x,0) circle(.11);
 \draw[cblue,fill=white] (\x,4) circle(.11);
}
\foreach \y in {1,2,3}{
 \draw[cblue,fill=white] (0,\y) circle(.11);
 \draw[cblue,fill=white] (4,\y) circle(.11);
}
\draw[corange,thick] (1,1) circle(.21);
\node[anchor=west] at (5,3.5) {$B$: flag $1$};
\node[anchor=west] at (5,2.5) {$C$: flag $0$};
\node[anchor=west,text=corange] at (5,1.5) {root $r$};
\node[anchor=west] at (5,.4) {$S=B\cup C$};
\end{tikzpicture}
\caption{Exact shielding in the conserved-flag model. Filled sites have flag one on $B$; open sites have flag zero on the collar $C$. Every bond touching the collar is switched off. Conditional on the complete target flag pattern, a good interior has exactly the Gibbs state $\rho_B$, independently of the remaining spins. The drawing is schematic, not a numerically verified violating block.}\label{fig:shield}
\end{figure}

\subsection{A full-exterior reset floor}
Let $R=(R_x)_{x\in\Lambda}$ be a classical reset pattern drawn independently of the input state, with law $\mu$. The associated channel resets entire physical sites:
\begin{equation}\label{eq:correlatedchannel}
 \N_{\mu,\Lambda}=\E_{R\sim\mu}\bigotimes_{x\in\Lambda}E_x^{R_x},
 \quad E_x^0=\id,\quad E_x^1=E_x.
\end{equation}
For $0<p_*\le1$, require
\begin{equation}\label{eq:resetfloor}
 \Pr_\mu(R_x=1\mid R_{\Lambda\setminus\{x\}}=u)\ge p_*
\end{equation}
for every supported conditioning. Let $\mathfrak M_\Lambda(p_*)$ be this class. It suffices to impose the condition at the chosen witness roots; imposing it at all sites gives a simpler volume-uniform definition. No finite correlation length, mixing, or translation invariance of $\mu$ is assumed. The equilibrium flag-event floor $a$ and the environmental reset floor $p_*$ concern different random variables.

Condition~\eqref{eq:resetfloor} is preserved when variables are marginalized: write it as the affine atom inequality
$\mu(1,u)\ge p_*[\mu(0,u)+\mu(1,u)]$ and sum over forgotten coordinates. An unconditional bound on $\Pr(R_x=1)$ would not suffice.

\begin{theorem}[Correlated-reset thermal exclusion]\label{thm:correlated}
Fix $\beta>2\cB$, $\Delta_f\in\R$, and $p_*\in(0,1]$. Choose \eqref{eq:flagspinwitness} with $q=p_*/2$, and pack $m$ disjoint copies of $S$ in $\Lambda$. Then
\begin{equation}\label{eq:correlatedbound}
 \begin{aligned}
 &\inf_{\mu\in\mathfrak M_\Lambda(p_*),\ \sigma}
 \frac12\norm{\rho^{\rm F}_{\beta,\Lambda}-\N_{\mu,\Lambda}(\sigma)}_1\\
 &\quad\ge 1-e^{-am/8}-e^{-a\epsilon^2m/16}
                         -e^{-a^2\epsilon^2m/32}.
 \end{aligned}
\end{equation}
The input $\sigma$ is arbitrary. The right side may be replaced by its maximum with zero. A single test works for all admissible pairs $(\mu,\sigma)$ and hence for their convex mixtures.
\end{theorem}
For each fixed choice of parameters, the block is finite and has positive packing density in large squares. Thus the infimum tends to one exponentially in $m$. Neither the density nor the constants are uniform as $p_*\downarrow0$, $|\Delta_f|\to\infty$, or the witness size changes. This is not a flag-free theorem and does not cover arbitrary coherent system--environment noise.

\subsection{The conditional operator-moment argument}
For disjoint cells, let $A_j$ be Hermitian contractions and let a classical label $s_j$ select a local channel $\Phi_{j,s_j}$. The labels may be correlated; $s_{-j}$ denotes all labels other than $s_j$. If
\begin{equation}\label{eq:conditionaladjoint}
 \E[\Phi_{j,s_j}^*(A_j)\mid s_{-j}]\succeq0,
\end{equation}
then, with $\Phi=\E_s\otimes_j\Phi_{j,s_j}$,
\begin{equation}\label{eq:conditionalmgf}
 \Phi^*\!\left(e^{-t\sum_j A_j}\right)\preceq
    (\cosh t)^m I\preceq e^{mt^2/2}I,\qquad t\ge0.
\end{equation}
Indeed, $e^{-tA_j}\preceq\cosh t\,I-\sinh t\,A_j$. Condition on all other labels, apply \eqref{eq:conditionaladjoint}, and tensor with their positive exponential factors. One label can be removed at cost $\cosh t$. The remaining marginal law still satisfies the same conditional positivity, so induction proves \eqref{eq:conditionalmgf}. For every input and every $b\ge0$,
\begin{equation}\label{eq:conditionaltail}
 \Pr_{\Phi(\sigma)}\Big(\sum_jA_j\le-bm\Big)\le e^{-b^2m/2}.
\end{equation}
This is an operator inequality before the input is inserted; entanglement of the input causes no factorization problem.

\paragraph{Competitor: condition on reset labels.}
For the thermal witness, take $A_j=\Pi_{{\rm good},j}\otimes \Wspin^{(j)}$. Conditional on all reset bits except the root bit, its reset probability is $p\ge p_*$. The matching root-flag block of $(\D_p^{(4)})^*(|f\rangle\langle f|\otimes\Wspin)$ is
\begin{equation}\label{eq:rootblock}
 (1-p)P+\left[\frac{p(1-q)}2-(1-p)q\right]E_r^{\rm spin}(P),
\end{equation}
and the opposite block is $p(1-q)E_r^{\rm spin}(P)/2$. Both are positive for $q\le p/(2-p)$, in particular for $q=p_*/2$. Other reset adjoints preserve positivity. Averaging within the cell gives \eqref{eq:conditionaladjoint}.

Use the fixed test
\begin{equation}\label{eq:correlatedtest}
 T=\one\Big\{\sum_{j=1}^mA_j\le-a\epsilon m/4\Big\}.
\end{equation}
\paragraph{Target: condition on conserved flags.}
On the target, condition on all flags. If $N\ge am/2$, the $N$ active witness outcomes are independent, lie in $[-1,1]$, and have means at most $-\epsilon$. Hoeffding's inequality gives rejection probability at most $e^{-a\epsilon^2m/16}$; add \eqref{eq:goodtail}. Every competitor has acceptance at most $e^{-a^2\epsilon^2m/32}$ by \eqref{eq:conditionaltail}. The difference of acceptance probabilities proves \eqref{eq:correlatedbound}. The target and competitor estimates use different structures and neither assumes product competing inputs.

\subsection{Independent readout and other spin channels}
For independent full-site depolarization, resolving a flag outcome gives the subnormalized spin map
\begin{equation}\label{eq:selective}
 \begin{aligned}
 T_{f,p}(A)&=(1-p)A_{ff}+\frac p2E_s(A_{00}+A_{11})\\
 &=\D_q^{\rm spin}\circ\chi_{f,p}(A),\qquad q=\frac p{2-p},\\
 \chi_{f,p}(A)&=(1-p/2)A_{ff}+\frac p2E_s(A_{\bar f\bar f}).
 \end{aligned}
\end{equation}
The residual $\chi_{f,p}$ is CP, not necessarily trace preserving. This exact, reference-safe factorization is why reading the flags does not remove all the spin noise. Choose a common lower bound $0<p_0\le1/2$ for the $p_i$, then take $0<q_0\le p_0/(2-p_0)$ and the corresponding witness. The unconditional test that rejects when $N<am/2$ and otherwise thresholds the active spin sum at $-\epsilon N/2$ yields
\begin{equation}\label{eq:independentbound}
 \inf_\sigma\frac12\norm{\rho^{\rm F}_{\beta,\Lambda}
                -(\otimes_i\D_{p_i}^{(4)})(\sigma)}_1
 \ge1-e^{-am/8}-2e^{-a\epsilon^2m/16}.
\end{equation}
Bad flag outcomes count as rejection; this is not a postselected preparation protocol.

\paragraph{A different channel class.}
The same flagged Hamiltonian also has half trace distance tending to one from the output set of every fixed nonunitary \emph{spin-qubit} channel $\Phi$, acting as $\id_f\otimes\Phi_s$, at $\beta>2\cB$ and any finite $\Delta_f$. Appendix~\ref{app:corner} proves this using outgoing- and incoming-corner steering to the four $Z$ and $X$ poles, together with the pure-output classification of Braun, Giraud, Nechita, Pellegrini, and \v Znidari\v c~\cite{Braun}. This statement is not about every nonunitary channel on a four-dimensional physical site: dephasing the already classical flags alone leaves the target unchanged.

\subsection{Why the conditional hypothesis matters}
The reset law $(1-p)\delta_{0^\Lambda}+p\delta_{1^\Lambda}$ has reset marginal $p$ at every site, but its channel applied to the target differs from the target by at most $p$ in half trace distance. Its full-exterior conditional floor is zero. Conversely, a classical reset-spin law
$\mu(s)\propto\exp(\sum_{x<y}J_{xy}s_xs_y+\sum_xh_xs_x)$, with $s_x=2R_x-1$ and $|h_x|+\sum_y|J_{xy}|\le B$, has floor at least $(1+e^{2B})^{-1}$, directly from its one-site conditional probability. No mixing assumption is needed. Finally, even independent noise cannot give a uniform conclusion when its strength vanishes too quickly: $\frac12\norm{\D_p^{\otimes N}(\rho)-\rho}_1\le Np$, so $p=N^{-2}$ defeats such a claim.

\section{Conditional floors do not imply terminal factors}\label{sec:parity}
We now ask a channel-level question, independent of the thermal target. For identical local dimension $d\ge2$, does a correlated reset channel have a decomposition
\begin{equation}\label{eq:factorproblem}
 \N=\D_q^{\otimes N}\circ\mathcal R,
 \qquad \mathcal R\text{ an arbitrary global CPTP channel}?
\end{equation}
There are three distinct assertions here. A replacement minorization has the form $\N-p\mathcal R_\tau$ CP with $0\le p\le1$, where $\mathcal R_\tau(X)=\Tr(X)\tau$ and $\tau$ is a state; it is an order comparison of maps. A full-exterior floor is the conditional probability statement \eqref{eq:resetfloor} for a specified classical reset representation. Equation~\eqref{eq:factorproblem}, by contrast, requires a single CPTP residual before independent local depolarization. These notions must not be identified. Doeblin theory also considers variants and relaxations of the order comparison~\cite{Hirche,George}; we use only the compositional question in this section. For $q<1$, invertibility of $\D_q$ makes the residual unique; its complete positivity can be tested on its Choi matrix.

\begin{theorem}[Parity-block extraction threshold]\label{thm:parity}
Let $\ell$ be odd and $0<\theta<1$. On $\ell$ sites define
\begin{equation}\label{eq:paritylaw}
 \begin{aligned}
 \mu_{\ell,\theta}(r)&=2^{-\ell}\big[1+\theta(-1)^{\sum_i r_i}\big],\\
 \mathcal C_{\ell,\theta}
 &=2^{-\ell}\big[(\id+E)^{\otimes\ell}
                       +\theta(\id-E)^{\otimes\ell}\big].
 \end{aligned}
\end{equation}
Its full-exterior reset floor is $(1-\theta)/2$; every proper reset marginal is independent Bernoulli$(1/2)$. Nevertheless, \eqref{eq:factorproblem} holds exactly if and only if
\begin{equation}\label{eq:qmax}
 0\le q\le q_{\max}(\ell,\theta)
       :=\frac{1-\theta^{1/\ell}}2.
\end{equation}
Thus $q_{\max}\sim-\log\theta/(2\ell)$.
\end{theorem}
The obstruction concerns complete positivity of the residual even though the channel itself is a positive classical mixture of reset maps. It holds in every fixed local dimension $d\ge2$. Appendix~\ref{app:parity} gives the full Choi-sector calculation, including multiplicities.

Exact failure of factorization is not yet operational separation. In fact,
\begin{equation}\label{eq:singleblockclose}
 \norm{\mathcal C_{\ell,\theta}-\D_{1/2}^{\otimes\ell}}_\diamond
                       =\theta(1-d^{-2})^\ell\longrightarrow0.
\end{equation}
A growing number of independent blocks is needed for a robust distance statement: vanishing exact-factor allowance and small single-block distance can coexist. Figure~\ref{fig:parity} displays both facts. In Theorem~\ref{thm:growing}, the block size grows slowly enough that the number of repetitions outweighs the shrinking witness gap.

\begin{figure*}[t]
\centering
\includegraphics[width=0.47\textwidth]{figures/parity_threshold.pdf}\hfill
\includegraphics[width=0.47\textwidth]{figures/parity_closeness.pdf}
\caption{Exact parity-block formulas at $\theta=1/2$, $d=2$ and odd block length $\ell$. (a) The full-exterior reset floor stays at $1/4$, while the largest compositional terminal factor $q_{\max}$ in \eqref{eq:qmax} tends to zero. (b) The single-block half diamond distance from independent half resets also tends to zero; this panel plots one half of the full norm in \eqref{eq:singleblockclose}, consistent with our distance convention. These are formula illustrations, not new simulations. Robust global separation uses a growing number of blocks as in Theorem~\ref{thm:growing}.}\label{fig:parity}
\end{figure*}

\begin{theorem}[Locally independent, globally separated family]\label{thm:growing}
Fix $d\ge2$ and $0<\theta<1$. Let $\ell_N$ be the largest positive odd integer not exceeding $\sqrt{\log N}$ for sufficiently large $N$, let $k_N=\lfloor N/\ell_N\rfloor$, and set
\begin{equation}\label{eq:growingfamily}
 \N_N=\mathcal C_{\ell_N,\theta}^{\otimes k_N}
                 \otimes\D_{1/2}^{\otimes(N-k_N\ell_N)}.
\end{equation}
This family has full-exterior reset floor $(1-\theta)/2$. Every reduced channel on fewer than $\ell_N$ sites equals independent $\D_{1/2}$ on those sites, including its action on reference-entangled inputs after other outputs are discarded. For every fixed $q\in(0,1]$,
\begin{equation}\label{eq:diamondseparation}
 \lim_{N\to\infty}\inf_{\mathcal R_N\ {\rm CPTP}}
 \frac12\norm{\N_N-\D_q^{\otimes N}\circ\mathcal R_N}_\diamond=1.
\end{equation}
\end{theorem}
For $0<q<1/2$, put $c_d=1-d^{-2}$ and
\begin{equation}\label{eq:epsparity}
 \epsilon_\ell=
 \left[\frac{c_d}{2(1-qc_d)}\right]^\ell
       \big[\theta-(1-2q)^\ell\big].
\end{equation}
Whenever $\epsilon_\ell>0$, the explicit bound for $k$ blocks is
\begin{equation}\label{eq:diamondfinite}
 \inf_{\mathcal R}\frac12\norm{\mathcal C_{\ell,\theta}^{\otimes k}
               -\D_q^{\otimes k\ell}\circ\mathcal R}_\diamond
             \ge1-2e^{-k\epsilon_\ell^2/8}.
\end{equation}
A Choi-state witness proves this against a larger competitor set than merely Choi states of residual channels: it allows every joint state behind the independent terminal factors. The arbitrary global nature of $\mathcal R$ is therefore included, not replaced by a product assumption.

The quantifiers are essential. The block size grows with $N$; these channels are not asserted to be restrictions of one fixed stationary finite-range noise environment. The limit is for each fixed $q$, not uniformly for $q=q_N\downarrow0$. Fixed-order local tomography alone cannot certify the compositional factor, but this does not contradict reconstruction under additional correlation assumptions~\cite{LiuWild}, nor does it establish a general obstruction to encoded recovery. For $d=4$, the same family belongs to the reset class in Theorem~\ref{thm:correlated}, illustrating why that thermal theorem need not proceed by extracting an independent terminal-noise layer.

\section{Scope and unresolved directions}\label{sec:discussion}
The central distinction is between finite-volume faithfulness and a volume-uniform allowance for a prescribed terminal channel. The Ising obstruction obtains its witness from the actual KMS state. The commuting theorem instead constructs the actual positive inverse image. The flagged theorem uses exact conditional Gibbs blocks, while the parity construction shows why a conditional reset floor need not reduce to independent terminal noise. These are related statements about positive preimages, but their models and hypotheses must not be exchanged.

Several limitations are substantive. The sufficient temperatures inherited from the growth construction are extreme, and the finite witnesses and margins can be impractically large or small. We provide no experiment-ready sizes, no optimized thermal threshold, and no volume-rate estimate for the flag-free theorem beyond the fixed-$k$ argument. The zero-field Ising result does not settle every rank-three channel; its perturbative rank-three examples do not fill that gap. The correlated theorem assumes classical, input-independent reset labels and exact flag conservation. Mere marginal reset rates, coherent environmental interactions, or generic flag-mixing perturbations are not covered. The growing parity-block construction is a volume-dependent family, not a stationary-environment result.

The archive records one-dimensional and near-commuting extensions, stability and circuit consequences, and a separate pressure-analyticity branch. Their additional assumptions are not silently included in the theorems above. A useful next step is to sharpen the present witness sizes or temperature scales, not to trade these model-specific hypotheses for an unrestricted preparation claim.

\section{Verification scope}\label{sec:formal}
The mathematical proofs and their Lean coverage are different objects. Supplied Lean evidence supports selected finite preimage and Kraus/Choi statements, a substantial commuting-preimage chain, and a conditional finite flagged witness. It does not cover the Ising/KMS argument, the thermodynamic amplification, or the correlated-reset and growing-block theorems. Analytic proofs of those statements are given in the text and Appendices~\ref{app:ising}, \ref{app:flag}, and~\ref{app:parity}.

Appendix~\ref{app:formal} records the exact boundaries, including the hypotheses retained by the finite flagged declaration. Replayed finite diagnostics and source/log integrity checks are evidence about those artifacts, not a new Lean compilation or an independent verification of the infinite-volume results.

\section{Research method and contributions}\label{sec:contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI, engineered its prototype orchestration and controls, and supervised research, criticism, repair, formalization, and publication preparation. AI models contributed substantively to hypothesis generation, derivations, code, literature comparisons, criticism, and writing. The repeated DRE, critic, blinded-review, and scoped Lean stages were internal research controls; they are not external human peer review. This account does not imply that Gladden personally performed every derivation. No unrecorded total for model computation or human effort is inferred.

This manuscript presents the retained results. The source and review records document editorial work, finite replays, literature checks and integrity checks. The source-to-Ising growth/equilibrium application and one-sided modular argument remain priorities for external mathematical review.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited at the points where their constructions, theorems, and methods enter, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. EQP AI supported the research program and manuscript preparation.

The accompanying package contains editable LaTeX, the independent AI assessment, a change log, source/version indices, an evidence map, diagnostics, and the supplied Lean sources and receipts. It includes the unchanged research lineage and indexed comparison texts with original URLs and version identifiers. A public versioned archive and clean-machine Lean rebuild remain pending; no public DOI is claimed.

\clearpage\onecolumn\appendix
\renewcommand{\theHequation}{\thesection.\arabic{equation}}
\section{The Ising proof and its source hypotheses}\label{app:ising}
\renewcommand{\theequation}{A\arabic{equation}}\setcounter{equation}{0}
This appendix proves Theorem~\ref{thm:ising} and Corollary~\ref{cor:field}. The growth mechanism is due to Bouch and Cao; the equilibrium input is BKU; the modular input is the standard bounded-right-multiplication criterion. We state the applications explicitly because an error in a strip direction, a temperature quantifier, or a thermodynamic transfer would change the conclusion.

\subsection{Positive histories and the sufficient growth scale}\label{app:growth}
Let $\mathscr L=[H^{\rm I}(0),\cdot]$. Its iterates have the same norms as those of $\delta=i\mathscr L$. In the one-site operator basis $I,X,iY,Z$, the commutator matrix for $-gX$ and $JZZ$ has nonnegative real entries when $g,J>0$. This is the homogeneous instance of Cao's positive-gauge construction~\cite[Sec.~III and Sec.~IV.C]{Cao}. Hence histories contributing to any fixed basis coefficient do not cancel.

Bouch's unfolded rooted square-lattice trees have arbitrarily large edge counts $n$ and descendant weights $w(e)$ satisfying
\begin{equation}\label{eq:treeweights}
 \prod_{e}w(e)\le\cB^n,\qquad \cB=4^{21}.
\end{equation}
This is the many-growth-orders input of Ref.~\cite[Secs.~6--7]{Bouch}; the sequence need not include every positive integer. For the Ising graph, each added child requires a $JZZ$ growth event followed by a $-gX$ activation before it can have children. The legal orders of the $2n$ events are counted by the rooted-tree ordering formula on the subdivided event tree:
\begin{equation}\label{eq:eventcount}
 N_n=\frac{(2n)!}{\prod_e 2w(e)(2w(e)-1)}
                   \ge\frac{(2n)!}{4^n\cB^{2n}}.
\end{equation}
Each event has its usual commutator factor two. Starting at $X_0$ requires no root activation; starting at $Z_0$ requires one extra $-gX_0$ commutator. All legal histories end in the same basis string for the chosen tree and seed. Its coefficient, and then the normalized tracial Hilbert--Schmidt norm, give
\begin{equation}\label{eq:isinggrowthfull}
 \norm{\mathscr L^{2n}X_0}_{2,\tau}
       \ge (2n)!\left(\frac{gJ}{\cB^2}\right)^n,
 \qquad
 \norm{\mathscr L^{2n+1}Z_0}_{2,\tau}
       \ge 2g(2n)!\left(\frac{gJ}{\cB^2}\right)^n.
\end{equation}
Because $\norm{A}_{2,\tau}\le\norm A$, taking the appropriate roots along this unbounded sequence yields \eqref{eq:seedgrowth}. Polynomial factors from the one-step shift disappear in the limiting root. The coupling dependence and the $X$ seed are recorded for this application; no new lattice-tree count is claimed.

\subsection{A single-phase KMS state at the required temperature}\label{app:equilibrium}
Write
\begin{equation}\label{eq:bkuform}
 H^{\rm I}(0)=2g(H_0+\lambda V),\quad
 H_0=\sum_x\frac{I-X_x}{2},\quad
 V=\sum_{\langle x,y\rangle}Z_xZ_y,\quad \lambda=\frac{J}{2g}.
\end{equation}
In the $X$ basis, $H_0$ has one product ground configuration. Take the radius-$1$ lattice neighborhood $U(x)$ in the convention of BKU, Sec.~2.1. Distribute the excitation cost as
$\Phi_x(s)=|U|^{-1}\sum_{y\in U(x)}n_y^X(s)$.
The sum remains $H_0$ on a torus. At an excited site this gives the pointwise Peierls constant $\gamma_0=1/|U(0)|$ in BKU Eq.~(2.6). There is one classical phase, so the coexistence-rank condition is vacuous. In the source norm,
\begin{equation}\label{eq:bkunorm}
 \lVert\!\lVert\!\lVert V\rVert\!\rVert\!\rVert_\Gamma=4e^{2\Gamma}.
\end{equation}
BKU Theorems~2.1 and~2.2~\cite{BKU} allow $\beta'=2g\beta\ge\beta_0$ and
$|\lambda|\le(e\beta_0\,4e^{2\Gamma})^{-1}=\lambda_0$.
Crucially, the perturbation threshold is uniform over these sufficiently low temperatures; increasing $\beta$ to meet the growth condition does not invalidate it. In the strict subregion \eqref{eq:isingparameters}, their conclusions provide exponential connected-correlation decay for each fixed pair of local observables and periodic local convergence to the mixture of stable phases. Here that mixture has only one term. The limiting Gibbs state is KMS for the local real-time dynamics. Translation and global $X$-flip invariance pass from the periodic finite-volume states to the limit.

These are the source conclusions used in the proof. In particular, we do not infer analyticity of the pressure from a source statement supplying only differentiability, nor use a complex-temperature continuation. A stronger pressure assertion retained in the research lineage is not needed here and is deferred.

\subsection{One-sided modular control with Gaussian regularization}\label{app:modular}
Suppose $A$ satisfies \eqref{eq:rightbounded}. In the KMS GNS representation, $B\Omega\mapsto BA\Omega$ extends to a bounded operator of norm at most $K$, commuting with the represented algebra. Norm approximation first extends the inequality from local to quasi-local $B$; bounded strong-* approximation extends it to the von Neumann closure. The finite-temperature KMS vector is cyclic and separating there. The spin quasi-local algebra is simple, so this nonzero representation is faithful and preserves the $C^*$ norm.

With our convention for real time, the modular automorphism group satisfies
$\sigma_t^\omega=\alpha_{-\beta t}$.
We use the norm identity for entire analytic elements from Ando et al., Lemma~2.4~\cite{Ando}, with its cited antecedents. To avoid a boundary-continuity or one-sided-domain assumption for the original $A$, define the norm-convergent Gaussian average
\begin{equation}\label{eq:gaussian}
 A_\tau=(4\pi\tau)^{-1/2}\int_{\R}e^{-t^2/(4\tau)}\alpha_t(A)\,dt,
 \qquad \tau>0.
\end{equation}
It is entire analytic, $\norm{A_\tau}\le\norm A$, and $A_\tau\to A$ in norm. Real-time invariance of $\omega$ preserves the right bound for each $\alpha_t(A)$; Minkowski's inequality in the GNS space therefore gives $\norm{A_\tau}_{\rm right}\le K$. For this entire element the modular identity is unambiguous:
\begin{equation}\label{eq:modularendpoint}
 \norm{\alpha_{-i\beta/2}(A_\tau)}
       =\norm{\sigma_{i/2}^\omega(A_\tau)}
       =\norm{A_\tau}_{\rm right}\le K.
\end{equation}
Gaussian smoothing bounds the entire orbit on every fixed horizontal strip. Real-time equivariance bounds the two horizontal boundaries uniformly in their real coordinates. Apply the scalar three-lines theorem to norming functionals to obtain
\begin{equation}\label{eq:lowerstrip}
 \norm{\alpha_z(A_\tau)}\le M_A:=\max\{\norm A,K\},
 \qquad -\beta/2\le\operatorname{Im}z\le0,
\end{equation}
uniformly in $\tau$. There is no inference here that $A^\dagger$ is right bounded.

\subsection{The differential identity restores a Hermitian disk}\label{app:ode}
Let $Q=Q^\dagger$ be local and smooth, and let $B=cQ+d\delta Q$ be right bounded, with $d\ne0$. Put $\lambda=-c/d$, $\mu=1/d$. Gaussian convolution commutes with the derivation on such elements. Thus the entire functions
$F_\tau(z)=\alpha_z(Q_\tau)$ and $G_\tau(z)=\alpha_z(B_\tau)$ satisfy
\begin{equation}\label{eq:variationconstants}
 F_\tau(z)=e^{\lambda z}Q_\tau+
               \mu\int_0^z e^{\lambda(z-w)}G_\tau(w)\,dw.
\end{equation}
For $0<r<\beta/2$, integrate along the straight segment in the lower half-disk and use \eqref{eq:lowerstrip}:
\begin{equation}\label{eq:halfdisk}
 \norm{F_\tau(z)}\le e^{|\lambda|r}
                  (\norm Q+|\mu|rM_B)=:B_r
       \quad (|z|\le r,\ \operatorname{Im}z\le0).
\end{equation}
Since $Q_\tau$ is Hermitian, $F_\tau(\bar z)^\dagger=F_\tau(z)$. Reflection is applied to this reconstructed Hermitian orbit, not to $B$. The same bound therefore holds on the whole disk. Cauchy's inequality yields
\begin{equation}\label{eq:cauchy}
 \norm{\delta^nQ_\tau}\le n!B_r r^{-n}.
\end{equation}
For every fixed $n$, $\delta^nQ$ has finite support in a finite-range model, and Gaussian convolution converges to it in norm. Send $\tau\downarrow0$ at fixed $n$, then take the limiting root and $r\uparrow\beta/2$. It follows that $a_Q\le2/\beta$. When $d=0$ and $c\ne0$, apply \eqref{eq:lowerstrip} directly to the Hermitian $Q$ and reflect. No inverse of $\delta-\lambda$ or nonresonance condition was used.

For a right-bounded one-site $A=a_0I+aX+bY+cZ$, right-boundedness is preserved by linear combinations and by the state-preserving flip $\Theta$. If $a\ne0$, then $(A+\Theta(A)-2a_0I)/(2a)=X$ would be right bounded. If $a=0$, the nonscalar part is $cZ-b\delta Z/(2g)$ and the preceding argument applies to $Q=Z$. Both alternatives contradict \eqref{eq:seedgrowth}. The only right-bounded one-site matrices are therefore scalar. Failure of the right-bound inequality at the finite $C$ of \eqref{eq:cpdom} supplies some local $B$ with
$\omega(A^\dagger B^\dagger BA)>C\omega(B^\dagger B)$.
Scale $P=B^\dagger B$ to a positive contraction, form $W$, and apply \eqref{eq:fixedk}. This proves the channel criterion in Theorem~\ref{thm:ising}.

\subsection{Which qubit channels satisfy the criterion?}\label{app:krausclassification}
For Choi rank four, $V_\Phi=M_2$ and every matrix is a multiplier. For rank two, suppose first that $V_\Phi$ contains an invertible $B$. Choose an independent $D\in V_\Phi$ and put $A=DB^{-1}$. Then $V_\Phi=\Span\{B,AB\}$. The two-dimensional Cayley--Hamilton identity implies $A^2B\in\Span\{B,AB\}$; hence $A$ is a nonscalar multiplier.

If every matrix in the two-dimensional space $V_\Phi$ is singular, write two independent rank-one matrices as $uv^\dagger$ and $xy^\dagger$. If both image vectors and both covectors were independent, a generic linear combination would be invertible. Thus the pencil has a common image or a common kernel. A common kernel contradicts $\sum_jK_j^\dagger K_j=I$. In the common-image case, the projection onto that one-dimensional image is a nonscalar left multiplier.

For rank three, write $V_\Phi=N^\perp$ in the Hilbert--Schmidt inner product. Invariance under left multiplication by $A$ is equivalent to $A^\dagger N\in\Span\{N\}$. If $N$ is invertible, this forces $A$ to be scalar. If $N$ has rank one, it admits nonscalar choices. Under vectorization, rank-one $N$ is exactly a product Choi-kernel vector. For rank one, trace preservation makes the single Kraus operator unitary and the multiplier algebra is scalar. This proves the listed channel classes without assuming that the multiplier is Hermitian.

\subsection{Longitudinal fields}\label{app:longitudinal}
For $h\ne0$, use the operator basis
$I,X,i\operatorname{sign}(h)Y,\operatorname{sign}(h)Z$.
The commutator matrix remains entrywise nonnegative and has the form $T_h=T_0+|h|R$, with $R$ entrywise nonnegative. In particular, the $Z$-seed histories in \eqref{eq:isinggrowthfull} remain available and $a_Z\ge\sqrt{gJ}/\cB$. The identity $\delta_hZ=-2gY$ is unchanged. Hence neither $L_+$ nor any nonscalar member of $\Span\{I,Y,Z\}$ is right bounded whenever the required KMS state exists.

For the normalized perturbation of $H_0$, the source norm is bounded by
\begin{equation}\label{eq:fieldbudget}
 q(h)=\frac{4J}{2g}e^{2\Gamma}
                   +\frac{|h|}{2g}e^\Gamma.
\end{equation}
Conditions \eqref{eq:isingparameters} and $|h|\le h_*=2ge^\Gamma\lambda_0$ give
$q(h)<3/(4e\beta_0)$, strictly inside the BKU allowance $1/(e\beta_0)$. The same periodic-limit and fixed-observable clustering conclusions hold for each such $h$. Apply \eqref{eq:dampingcertificate}, the differential argument, and the amplifier. This proves Corollary~\ref{cor:field}. We do not use the lost flip symmetry to separate an arbitrary $X,Y,Z$ combination at nonzero $h$.

\section{Simultaneous positivity of the commuting preimage}\label{app:commuting}
\renewcommand{\theequation}{B\arabic{equation}}\setcounter{equation}{0}
We prove Theorem~\ref{thm:commuting} for the fixed physical Hamiltonian $H_V$. Every insertion set below refers to that same ambient system; changing an allowed insertion set does not change the Hamiltonian.

\subsection{Localization and compatible components}
Let $H_{\bar S}=H_V-H_S$. It is supported outside $S$ and commutes with $H_S$. Pulling the two $e^{-\beta H_{\bar S}/2}$ factors through the one-site maps and cancelling them proves \eqref{eq:localization}. Since $\norm{H_S}\le g_0|S|$, complete contractivity of resets gives $\norm{Q_S}\le e^{2\beta g_0|S|}$. For $M_i=F_i$, the amplification-safe norm gives
\begin{equation}\label{eq:generalinsertionbound}
 Q_S=Q_S^\dagger,\qquad
 \norm{Q_S}\le e^{2\beta g_0|S|}\prod_{i\in S}\eta_i.
\end{equation}
An invertible Hermiticity-preserving map has a Hermiticity-preserving inverse, which justifies the first statement.

If $C,D$ are distinct graph components of $S$, no interaction term touches both. The operators $H_C,H_D$ commute, and $H_C$ is supported outside $D$, while $H_D$ is supported outside $C$. For $A$ supported outside $D$, $B$ supported outside $C$, and $AB=BA$, the bimodule identities give
\begin{equation}\label{eq:bimodule}
 M_C(A)M_D(B)=M_CM_D(AB)=M_CM_D(BA)=M_D(B)M_C(A).
\end{equation}
The same identities show that $M_C(A)$ commutes with $H_D$ when $A$ does. Applying this to the local exponentials in \eqref{eq:localization} yields
\begin{equation}\label{eq:componentfactor}
 Q_S=\prod_{C\in\operatorname{comp}(S)}Q_C,
 \qquad [Q_C,Q_D]=0\quad\text{for compatible components}.
\end{equation}
Compatibility means disjoint and nonadjacent in the interaction graph. Enlarged operator supports can overlap; equation~\eqref{eq:bimodule}, not disjointness of those supports, proves commutation. No commutation is imposed on incompatible weights.

\subsection{The ordered matrix-ratio induction}
For each nonempty connected set $C$, fix a matrix weight $w_C$, with compatible weights commuting and $\norm{w_C}\le u^{|C|}$. For an allowed insertion set $A$, define
\begin{equation}\label{eq:matrixgas}
 Z_A=\sum_{\substack{\mathcal F\text{ compatible}\\C\subseteq A\ (C\in\mathcal F)}}
                       \prod_{C\in\mathcal F}w_C,
 \qquad Z_\varnothing=I.
\end{equation}
At most $a_G^m$ connected size-$m$ sets contain a fixed site: a deterministic spanning tree and its depth-first walk give at most $\Delta_G^{2(m-1)}$ possibilities, and $a_G=\max(4,\Delta_G^2)$ also covers degrees zero and one. The closed graph neighborhood obeys $|N[C]|\le(\Delta_G+1)|C|$.

Separating polymer families according to the unique polymer through $x\in A$ gives the exact recursion
\begin{equation}\label{eq:matrixrecurrence}
 Z_A=Z_{A\setminus\{x\}}+
       \sum_{\substack{C\subseteq A\text{ connected}\\x\in C}}
                          w_C Z_{A\setminus N[C]}.
\end{equation}
This is the subset-gas recursion familiar from scalar polymer theory~\cite[Sec.~3]{Bissacot}, with the displayed multiplication order retained. Set $r=(\Delta_G+1)/(\Delta_G+2)$. We inductively prove
\begin{equation}\label{eq:ratios}
 \norm{Z_AZ_{A\setminus\{x\}}^{-1}-I}\le1-r,
 \qquad \norm{Z_{A\setminus\{x\}}Z_A^{-1}}\le r^{-1}.
\end{equation}
For $B\subseteq A'$, an increasing one-site chain $B=B_0\subset\cdots\subset B_k=A'$ gives the ordered identity
\begin{equation}\label{eq:telescoperatios}
 Z_BZ_{A'}^{-1}=(Z_{B_0}Z_{B_1}^{-1})\cdots
                               (Z_{B_{k-1}}Z_{B_k}^{-1}).
\end{equation}
All factors on the right concern smaller sets when used in \eqref{eq:matrixrecurrence}. Multiply that recursion on the right by $Z_{A\setminus\{x\}}^{-1}$ and use the inductive bound. At most $(\Delta_G+1)|C|-1$ sites are restored in the telescoping ratio. Consequently
\begin{equation}\label{eq:ratioestimate}
 \begin{aligned}
 \norm{Z_AZ_{A\setminus\{x\}}^{-1}-I}
 &\le\sum_{m\ge1}a_G^m u^m r^{-((\Delta_G+1)m-1)}\\
 &=r\sum_{m\ge1}\left[a_Gu r^{-(\Delta_G+1)}\right]^m
 \le1-r
 \end{aligned}
\end{equation}
provided $a_Gu r^{-(\Delta_G+1)}\le1-r$. Since $1-r<1$, the ratio is invertible and its inverse has norm at most $1/r$. This closes the induction without permuting incompatible matrices. In particular, every $Z_A$ is invertible.

\subsection{The physical inverse-image homotopy}
For depolarization, take $M_i=E_i$ and
$w_C=(-1)^{|C|}(\prod_{i\in C}p_i)Q_C$.
Expanding $\prod_i(\id-p_iE_i)$ and using \eqref{eq:componentfactor} gives the actual preimage
\begin{equation}\label{eq:resetpreimagegas}
 \sigma_V=\left[\prod_i(1-p_i)^{-1}\right]\rho^{1/2}Z_V\rho^{1/2}.
\end{equation}
Its weight bound has $u=e^{2\beta g_0}\max_i p_i$. For general channels, take $M_i=F_i$ and $w_C=Q_C$; then
\begin{equation}\label{eq:generalpreimagegas}
 (\otimes_i\Phi_i^{-1})(\rho)=\rho^{1/2}Z_V\rho^{1/2},
 \qquad u=e^{2\beta g_0}\max_i\eta_i.
\end{equation}
Scaling all $p_i$ by $t\in[0,1]$, or all $F_i$ by $t$, gives a Hermitian continuous path $Z_V(t)$ starting at $I$ and remaining invertible by \eqref{eq:ratioestimate}. Its eigenvalues cannot cross zero. Thus $Z_V(1)>0$ and the inverse image is strictly positive. The inverse of an invertible trace-preserving linear map is trace preserving, so the preimage has trace one; reconstruction is the defining inverse identity.

The condition on $u$ is precisely the threshold $\psharp$ in \eqref{eq:psharp}. Since $(1-1/(\Delta_G+2))^{\Delta_G+1}>e^{-1}$, the simpler $\pcom$ is smaller. This proves Theorem~\ref{thm:commuting}. Iterating the inverse-ratio estimate also gives $\norm{Z_V^{-1}}\le r^{-|V|}$; along the positive path, $Z_V\succeq r^{|V|}I$. This is only a volume-dependent lower eigenvalue bound, not a uniform spectral gap for the global state.

\section{Finite flagged witnesses and their amplification}\label{app:flag}
\renewcommand{\theequation}{C\arabic{equation}}\setcounter{equation}{0}
\subsection{From a norm violation to a normalized spin witness}
For the active-block Gibbs state, set $M=\rho_B^{-1/2}E_r(\rho_B)\rho_B^{-1/2}$ and $\lambda=\norm M$. If $q\lambda\ge2$, choose a unit top eigenvector $v$ of $M$ and put
\begin{equation}\label{eq:normalizedP}
 u=\frac{\rho_B^{-1/2}v}{\norm{\rho_B^{-1/2}v}},\qquad
 P=|u\rangle\langle u|,\qquad \Wspin=P-qE_r(P).
\end{equation}
Self-adjointness and idempotence of $E_r$ give
\begin{equation}\label{eq:finiteepsilon}
 \begin{aligned}
 (\D_q^{\rm spin})^*(\Wspin)&=(1-q)P,\\
 -\Tr(\rho_B\Wspin)&=\frac{q\lambda-1}{\norm{\rho_B^{-1/2}v}^2}
          \ge\lambda_{\min}(\rho_B)
          \ge 2^{-|B|}e^{-2\beta E_B},
 \end{aligned}
\end{equation}
where $E_B\ge\norm{H_B}$; for the unit-strength internal ZX bonds, $E_B=2|B|$ is sufficient. Also $-qI\preceq\Wspin\preceq I$. The Pauli twirl gives $\lambda\ge G_B^2/4$, where
$G_B=\norm{e^{\beta H_B/2}X_re^{-\beta H_B/2}}$.
Thus $G_B^2\ge8/q$ is sufficient. Bouch's sign-controlled histories on the corner-compatible squares make $G_B$ unbounded when $\beta/2>\cB$~\cite[Sec.~7, Fig.~4, and Eq.~(7.11)]{Bouch}. A sufficiently large finite square supplies the input of \eqref{eq:normalizedP}. The explicit margin is positive but can be extraordinarily small.

\subsection{Exact shielding and a uniform finite-event bound}
All flags commute with \eqref{eq:flagHamiltonian}. Fixing their values therefore gives an ordinary block-diagonal decomposition of the Gibbs operator. On a good cell, every bond from $B$ to its complement has a zero flag factor. Conditional on all flags, the Hamiltonian is a tensor sum containing $H_B$ and no coupling from its spins to the rest. Scalar flag energies cancel on normalization, the collar spin Hamiltonian vanishes, and the conditional state factors exactly. This remains true for any exterior flag configuration and any exterior active components.

If two assignments differ only within $S$, their conditional spin Hamiltonians, including scalar flag energies, differ by norm at most $K_S$. For finite Hermitian $A,V$, Duhamel differentiation and cyclicity of the trace give
\begin{equation}\label{eq:logtrace}
 \frac{d}{dt}\log\Tr e^{-\beta(A+tV)}
       =-\beta\Tr(V\rho_t),\qquad
 \left|\frac{d}{dt}\log\Tr e^{-\beta(A+tV)}\right|
       \le\beta\norm V.
\end{equation}
Compare every assignment with the good one and sum the at most $2^{|S|}$ relative weights. This proves \eqref{eq:flagfloor}. The bound depends on the fixed cell, not on the size or norm of the exterior Hamiltonian.

Let $Y_j$ indicate a good cell. The all-exterior flag bound implies $\E[Y_j\mid Y_1,\ldots,Y_{j-1}]\ge a$ by averaging over the remaining flags. Therefore, for $t\ge0$,
\begin{equation}\label{eq:flagcountmgf}
 \E e^{-t\sum_jY_j}\le(1-a+ae^{-t})^m.
\end{equation}
Choosing $t=\log2$ bounds $\Pr(N<am/2)$ by
$\exp[-am(1-\log2)/2]\le e^{-am/8}$.
This proof explains why a mere marginal event probability would be insufficient.

\subsection{Selective full-site noise and an unconditional test}
For a flag--spin operator written in flag blocks $A_{ff'}$, full-site depolarization followed by flag outcome $f$ yields the first line of \eqref{eq:selective}. Substituting its displayed $q$ and $\chi_{f,p}$ proves the identity on every matrix, hence with arbitrary references. The residual is CP as a positive sum of a flag compression and a replacement map. It is not claimed to be a channel on each branch.

The coefficient $q=p/(2-p)$ is the largest universal spin-depolarizing factor in this selective map. Indeed, for a proposed larger $q<1$, its unique inverse residual on the matching flag block has the form
\begin{equation}\label{eq:selectivesharp}
 \frac{1}{1-q}\left[(1-p)\id+
           \left(\frac p2-q(1-p/2)\right)E_s\right].
\end{equation}
The coefficient of $E_s$ is negative. Its Choi matrix then has a negative eigenvalue orthogonal to the maximally entangled vector. The calculation is a specialized CP-factorization identity, not a general identification of conditional noise with Doeblin minorization.

For heterogeneous independent strengths $p_i\ge p_0$, first extract the common terminal $\D_{p_0}$ by the scalar depolarizing composition law. If necessary, reduce $p_0$ to $\min(p_0,1/2)$ to avoid a singular endpoint. Apply \eqref{eq:selective} to all selected roots and condition on the entire observed flag pattern. After normalization, the selected spin state still has common terminal factors $\D_{q_0}$ acting on an arbitrary joint state. Conditioning has not made that state a product.

The target rejects the adaptive test only if $N<am/2$ or the independent active target witness outcomes deviate upward by $\epsilon N/2$. These probabilities are bounded by $e^{-am/8}$ and $e^{-a\epsilon^2m/16}$. On the competitor, conditional on any flag outcome with $N\ge am/2$, the operator-moment argument bounds acceptance by the latter exponential. This proves \eqref{eq:independentbound}. Every flag outcome is assigned an outcome of the final test; no success probability is discarded.

For correlated resets, one must instead condition on the unobserved reset bits to establish \eqref{eq:rootblock}. A whole cell's reset pattern is the label in \eqref{eq:conditionaladjoint}. Marginalizing unused exterior bits preserves the floor, and conditioning on other cell labels preserves the root inequality. The moment induction in the main text then applies to the fixed, nonadaptive flag-weighted test. It does not assert a residual product channel after observing the flags.

\subsection{Every fixed nonunitary spin-qubit channel}\label{app:corner}
For completeness, we give the additional finite witness used at the end of Section~\ref{sec:correlated}. Let $B_j=\{0,\ldots,L_j\}^2$ contain Bouch's reflected unfolded tree, with outgoing root $0$. The actual source tree proceeds right/down from its root; reflection in the second coordinate gives the right/up convention. The root remains a corner when the square is enlarged. Bouch's coefficient estimate persists: the selected histories remain inside the square, and his sign argument for additional histories is unchanged. Thus
\begin{equation}\label{eq:cornergrowth}
 G_j=\norm{e^{\beta H_{B_j}/2}X_0e^{-\beta H_{B_j}/2}}\longrightarrow\infty
\end{equation}
along a suitable sequence when $\beta>2\cB$.

At an outgoing corner every incident term contains $Z_0$, so
\begin{equation}\label{eq:cornerblocks}
 H_{B_j}=|0\rangle\langle0|\otimes H_+
          +|1\rangle\langle1|\otimes H_-,\qquad
 \rho_{B_j}=\frac{|0\rangle\langle0|\otimes A+
                    |1\rangle\langle1|\otimes B}{\Tr(A+B)},
\end{equation}
where $A=e^{-\beta H_+}$, $B=e^{-\beta H_-}$. The two off-diagonal blocks of $\rho_{B_j}^{-1/2}X_0\rho_{B_j}^{1/2}$ show that
\begin{equation}\label{eq:rayleigh}
 G_j^2=\max\left\{
       \sup_{v\ne0}\frac{\langle v|A|v\rangle}{\langle v|B|v\rangle},
       \sup_{v\ne0}\frac{\langle v|B|v\rangle}{\langle v|A|v\rangle}
                     \right\}.
\end{equation}
Conjugating all nonroot spins by $Y$ fixes each internal ZX bond and exchanges $H_+$ and $H_-$. The two suprema are therefore equal to $G_j^2$. Rank-one effects on the remaining spins condition the root to fidelity
\begin{equation}\label{eq:cornerfidelity}
 r_j=\frac{G_j^2}{1+G_j^2}\longrightarrow1
\end{equation}
toward either $Z$ pole, with strictly positive finite success probability. This inference uses the block-classical root structure in \eqref{eq:cornerblocks}; an arbitrary divergent modular norm would not imply it.

The site reflection $x\mapsto(L_j,L_j)-x$ followed by a Hadamard on every spin leaves $H_{B_j}$ invariant: the Hadamard swaps ZX to XZ and the reflection reverses the edge. It maps $Z$ at the outgoing corner to $X$ at the incoming corner. The same construction therefore provides the two $X$ poles. Let $\mathcal P=\{(I\pm Z)/2,(I\pm X)/2\}$.

For a qubit channel, define $h_\Phi(\pi)=\lambda_{\max}(\Phi^*(\pi))$. A nonunitary qubit channel cannot have all the projectors in $\mathcal P$ as pure outputs, by Braun et al., Theorem~IV.9~\cite{Braun}. In this special case a short Stinespring argument suffices: producing both orthogonal $Z$ poles requires orthogonal pure inputs, whose isometric images have environment vectors $e_0,e_1$. Producing also the $X$-plus pole requires $|\langle e_0,e_1\rangle|=1$, making the channel unitary. Hence some $\pi\in\mathcal P$ has $h=h_\Phi(\pi)<1$.

Choose $j$ with $r_j>h$ and let $E$ be the corresponding reference effect. Then
\begin{equation}\label{eq:cornerwitness}
 W=(hI-\pi)\otimes E,\qquad
 \Tr(\rho_{B_j}W)=q_j(h-r_j)<0,\qquad
 (\Phi^*\otimes\id)(W)=(hI-\Phi^*(\pi))\otimes E\succeq0,
\end{equation}
where $q_j>0$ is the conditioning probability. Tensor with the good flag projector, use exact shielding, and amplify as in Section~\ref{sec:correlated}. This proves the fixed-channel spin statement without clustering. The tiny conditioning probability is retained in the negative margin, not treated as a free postselection resource.

A retained common-test extension uses
$\eta(\Phi)=1-\min_{\pi\in\mathcal P}h_\Phi(\pi)$.
On a compact family of nonunitary qubit channels it has a positive minimum. Four disjoint groups of cells, one for each pole, provide a test independent of the chosen homogeneous channel: the target passes all groups, while every channel is deficient in at least one. This also handles convex mixtures in which a single homogeneous channel is selected jointly with its pre-noise input. A known heterogeneous spatial assignment can instead choose the appropriate direction at each root. These are different statements; arbitrary hidden spatial assignments are not covered by the homogeneous common test.

\section{Parity blocks: complete positivity and distance}\label{app:parity}
\renewcommand{\theequation}{D\arabic{equation}}\setcounter{equation}{0}
\begin{figure}[t]
\centering
\includegraphics[width=0.72\textwidth]{figures/finite_witness_gap.pdf}
\caption{Positive values of the retained witness formula \eqref{eq:epsparity}, for $d=2$, $\theta=1/2$ and the labeled fixed terminal strengths. Nonpositive values are omitted because \eqref{eq:diamondfinite} is stated for $\epsilon_\ell>0$. The decaying finite-block gap explains the need for many blocks in that sufficient test; it is not an optimal distinguishability or sample-complexity claim.}\label{fig:witness}
\end{figure}

\subsection{The exact inverse Choi spectrum}
Summing \eqref{eq:paritylaw} over any unobserved reset bit cancels the parity term. This proves the proper-marginal statement. Conditioning on all other bits leaves reset probability $(1\pm\theta)/2$, so the floor is exactly $(1-\theta)/2$.

For $q<1$, the only candidate residual in \eqref{eq:factorproblem} is
$\mathcal R=(\D_q^{-1})^{\otimes\ell}\mathcal C_{\ell,\theta}$.
It is automatically trace preserving. Since $E^2=E$, elementary inversion gives its normalized Choi matrix as
\begin{equation}\label{eq:inversechoi}
 J(\mathcal R)=
 \frac{[\Omega_d+(1-2q)I/d^2]^{\otimes\ell}
            +\theta[\Omega_d-I/d^2]^{\otimes\ell}}
      {[2(1-q)]^\ell}.
\end{equation}
The two terms diagonalize simultaneously in the decomposition into the range of $\Omega_d$ and its orthogonal complement at each reference--output pair. The sector with $k$ orthogonal factors has eigenvalue
\begin{equation}\label{eq:sectorvalues}
 \lambda_k=
 \frac{[1+(1-2q)/d^2]^{\ell-k}[(1-2q)/d^2]^k
       +\theta[1-d^{-2}]^{\ell-k}[-d^{-2}]^k}
      {[2(1-q)]^\ell},
 \quad\text{multiplicity }\binom\ell k(d^2-1)^k.
\end{equation}
For $0\le q<1/2$, set $u=1-2q\in(0,1]$. Even $k$ give positive eigenvalues. For odd $k$, positivity is equivalent to
\begin{equation}\label{eq:oddcondition}
 u^k\left(\frac{d^2+u}{d^2-1}\right)^{\ell-k}\ge\theta.
\end{equation}
The left side is at least $u^\ell$, with equality for the permitted odd sector $k=\ell$. Thus all sectors are positive if and only if $(1-2q)^\ell\ge\theta$. For $1/2\le q<1$, the all-orthogonal eigenvalue is
\begin{equation}\label{eq:negativechoi}
 \lambda_\ell=\frac{(1-2q)^\ell-\theta}{[2(1-q)d^2]^\ell}<0.
\end{equation}
For $q=1$, a full-reset output cannot reproduce the nonconstant channel $\mathcal C_{\ell,\theta}$. This proves both necessity and sufficiency in Theorem~\ref{thm:parity}. A classical domination coupling would leave residual resets dependent on the extracted Bernoulli pattern; it does not circumvent the Choi obstruction.

For comparison, the difference in \eqref{eq:singleblockclose} is
$\theta 2^{-\ell}(\id-E)^{\otimes\ell}$.
An orthogonal Weyl-unitary representation has absolute coefficient sum $\theta(1-d^{-2})^\ell$, giving the diamond-norm upper bound. A maximally entangled input gives orthogonal Choi vectors and attains the same trace norm, proving equality. This explains why the exact extraction threshold alone is not an operational separation theorem.

\subsection{A normalized Choi witness}
Fix $0<q<1/2$, let $c_d=1-d^{-2}$, and put
\begin{equation}\label{eq:bellwitness}
 Q=I-\Omega_d,\qquad
 B_q=\frac{Q-qc_dI}{1-qc_d}.
\end{equation}
Its eigenvalues are $1$ on $Q$ and $-qc_d/(1-qc_d)$ on $\Omega_d$, so $\norm{B_q}\le1$. Since $(\id\otimes E)(\Omega_d)=I/d^2$, direct substitution yields
\begin{equation}\label{eq:belladjoint}
 (\id\otimes\D_q)^*(B_q)=\frac{1-q}{1-qc_d}Q\succeq0.
\end{equation}
For $A_\ell=B_q^{\otimes\ell}$, tensor positivity therefore holds after the terminal channel on the entire block. The identity and reset Choi states have $B_q$ means
\begin{equation}\label{eq:bellmeans}
 u_q=-\frac{qc_d}{1-qc_d},\qquad
 v_q=\frac{c_d(1-q)}{1-qc_d}.
\end{equation}
Averaging over the parity law gives, for odd $\ell$,
\begin{equation}\label{eq:paritymean}
 \Tr[J(\mathcal C_{\ell,\theta})A_\ell]
   =\left(\frac{u_q+v_q}{2}\right)^\ell
       +\theta\left(\frac{u_q-v_q}{2}\right)^\ell
   =-\epsilon_\ell,
\end{equation}
with $\epsilon_\ell$ as in \eqref{eq:epsparity}. It is positive for all sufficiently large odd $\ell$ at fixed $q>0$.

For $k$ independent blocks the target Choi state is a product, while every competitor Choi state has the form
$(\id\otimes\D_q^{\otimes k\ell})(\tau)$ for a joint state $\tau$. We allow \emph{all} joint states $\tau$, a superset of those arising from CPTP residuals. Use the test
$T_k=\one\{\sum_{j=1}^kA_{\ell,j}\le-k\epsilon_\ell/2\}$.
Hoeffding's inequality for the product target and the operator bound \eqref{eq:belladjoint} for the competitor each give error at most $e^{-k\epsilon_\ell^2/8}$. Their difference is a Choi-state trace-distance lower bound. The normalized maximally entangled input is admissible in the diamond norm, so the same bound proves \eqref{eq:diamondfinite}. No converse bound from Choi trace distance to diamond distance is used.

\subsection{One family for every fixed positive terminal strength}
For fixed $q\in(0,1/2)$, put $r_q=c_d/[2(1-qc_d)]>0$. The bracket in \eqref{eq:epsparity} tends to $\theta$. With $\ell_N$ and $k_N$ as in \eqref{eq:growingfamily},
\begin{equation}\label{eq:exponentscale}
 \log(k_N\epsilon_{\ell_N}^2)
  =\log N-\log\ell_N+2\ell_N\log r_q+O(1)
  \longrightarrow+\infty.
\end{equation}
Discarding the unused sites cannot enlarge distinguishability and leaves the same tested terminal factors on the retained output sites, even for a global residual. Thus \eqref{eq:diamondfinite} proves \eqref{eq:diamondseparation}. For $q\ge1/2$, factor a fixed $\D_{q_0}$ with, for example, $q_0=1/4$ from $\D_q$ using $1-q=(1-q_0)(1-s)$, $s\in[0,1]$. The stronger-terminal-noise class is contained in the $q_0$ class, so its lower bound follows as well.

Every selected subset of fewer than $\ell_N$ physical sites is a proper subset of each parity block it meets. Its reset labels are therefore independent fair bits, also independent between blocks. Trace preservation of discarded local channels then establishes equality of the reduced channel on all full-register inputs and with arbitrary references. The claim does not supply a fixed infinite-volume stationary noise law; changing block size with $N$ is part of the construction.

\section{Formal verification and computational evidence}\label{app:formal}

The supplied Lean~4/mathlib acceptance covers the \emph{selected finite} results below. Its 30 October 2026 all-module cold run records 47 canonical modules and 291 axiom audits using only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. These are supplied records, not a new compilation for this manuscript. The editable package lists the source bindings and receipts in \texttt{notes/FORMAL\_SCOPE.md}.

For commuting Gibbs states, the accepted chain constructs actual inverse-channel outputs and proves positivity, trace one, and forward reconstruction. It includes tensor localization, compatible-component factorization, connected-set counting, the fixed-ambient matrix gas, ordered ratios, and the actual inverse-image path. The formal endpoint in \texttt{C132SourceThresholds.lean} allows $\eta_i\le\psharp$ for invertible Hermiticity- and trace-preserving maps under its amplification and interaction hypotheses. Theorem~\ref{thm:commuting} retains its strict CPTP bound. Heterogeneous and zero depolarizing strengths are included in the accepted chain. Finite faithful-state results establish the one-site preimage supremum, inverse-square-root reset norm and rank-one witnesses. Literal twirls are verified for dimensions two and four; the general-dimensional error-basis notation here is finite analytic algebra. The Choi and Schr\"odinger-side reference-domination criteria in \texttt{C132KrausCertificate.lean} allow general multipliers. Its adjoint witness theorems assume Hermitian multipliers. Equation~\eqref{eq:localwitness} treats general multipliers by analytic duality.

The flagged endpoint is a finite free-boundary $B$-plus-collar system with general Hermitian gated blocks. Conditional on an actual B-spin imaginary-time norm violation, it proves normalized Gibbs compression, a positive \emph{finite} event weight, the full-site reset factor $1/2$, and a witness against root reset with permitted rest Kraus operations and arbitrary entangled PSD inputs. The exact declaration is \texttt{C132.FlagFinite.\allowbreak finite\_growth\_isolated\_droplet\_witness}. It does not establish Bouch growth or a violating box, instantiate all homogeneous square-lattice support/translation data, transfer the isolated state to an arbitrary enclosing Gibbs marginal, or give a volume-uniform event weight.

Ising growth/KMS, thermodynamic limits, pressure, clustering, and asymptotic distance statements are not formally verified. The later extensions remain analytic, including the non-Hermitian differential argument, field interval, selective readout, correlated moment induction, parity threshold, and diamond separation. Earlier Ising results are not swept into the finite acceptance either.

The publication source/log audit matched the 47 canonical sources and saved logs to their pins and rechecked the 291 recorded axiom entries: 867 integrity assertions passed. Lean was unavailable, so no fresh compilation is claimed. The saved execution of five diagnostic scripts passed 3,240 finite assertions. These check finite algebra, matrices, countercontrols and bound evaluations, not Bouch-scale simulations or infinite-volume theorems. Scripts, new outputs and original evidence are separated in the package.

\paragraph{Checks for this revision.}
The unchanged diagnostic and integrity scripts were replayed again during the independent AI editorial review, with the same passing totals. Outputs are retained separately from the supplied receipts. Neither this replay nor the manuscript build is a new Lean compilation. The archive retains the original source pins and the separate findings in \texttt{notes/DEFERRED\_FINDINGS.md}.

\clearpage
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}